\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Strict support constraints on quantum equilibrium: fermionic interpolation and spin-chain witnesses},pdfauthor={Mark Gladden}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\ii}{\mathrm{i}}
\newcommand{\Diss}[1]{\mathcal D[#1]}
\newcommand{\calL}{\mathcal L}
\newcommand{\Rnoise}{\mathcal R}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\av}[1]{\langle#1\rangle_\rho}
\newcommand{\HS}[1]{\lVert#1\rVert_{2,\mathrm n}}

\title{Strict support constraints on quantum equilibrium:\\fermionic interpolation and spin-chain witnesses}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We ask when strictly supported dissipative jumps can preserve a quantum equilibrium state exactly. For faithful, translation-invariant, number-conserving Gaussian states on finite fermionic rings, we prove that nonzero stationary noise with jumps on at most $r$ consecutive CAR modes exists exactly when two nonnegative trigonometric polynomials of degree at most $r-1$ interpolate the mode occupation ratios. This criterion allows arbitrary nonlinear, inhomogeneous, and mixed-parity jumps, together with global Hamiltonian compensation. Every feasible target admits a same-support linear bath satisfying both GNS and KMS detailed balance. For hopping rings, $N\ge4r-2$ excludes nonzero stationary noise at every finite $\beta t\ne0$; the adjacent size boundary is attained at sufficiently high temperature. On five modes we determine the complete minimum-support transition, including its primitive boundary bath, and an explicit residual drift bound. For ordinary tensor spins, a separate conserved-charge construction excludes one- and two-neighbor-spin stationary noise in the periodic XX chain. It gives the conservative sufficient bound of even $N\ge2^{80}$ at every finite $\beta\ne0$, and an explicit even-$N\ge56$ benchmark at $\beta=1/2$. The witness densities occupy at most eight spins, while their optimal coefficient cost per response margin diverges as $\beta^{-9}$ within the specified three-charge span. The spin proof combines analytic arguments with exact interval certificates.
\end{abstract}
\vspace{0.8em}]
\section{Introduction}
How much spatial support must dissipative jumps have to preserve a prescribed equilibrium state exactly? Locality of the Hamiltonian does not by itself answer this question. We ask whether \emph{any nonzero dissipation} with a given support constraint can leave the target stationary, allowing cancellation between different dissipators and an arbitrary coherent correction. Unique preparation and its rate are subsequent questions: an obstruction to stationarity already excludes every thermalizer in the allowed class.

Our central result is an exact finite-ring criterion for faithful, translation-invariant, number-conserving fermionic Gaussian targets. Each jump may be an arbitrary operator in an interval CAR algebra; the dynamics need not be Gaussian preserving, translation invariant, or reversible. Nevertheless, existence at interval length $r$ is equivalent to an interpolation problem for two nonnegative trigonometric polynomials of degree at most $r-1$ (Theorem~\ref{thm:CAR}). Their values balance the mode occupations, while nonnegativity on the \emph{whole circle} imposes the spatial-support constraint. Whenever this criterion is feasible, scalar Fej\'er--Riesz factorization supplies a same-support linear loss/gain bath satisfying both GNS and KMS detailed balance. The conclusion concerns which targets are feasible, rather than an equivalence of the original dynamics to that bath.

For nearest-neighbor hopping, this criterion has sharp consequences. Too many distinct cosine nodes make the exponential occupation ratios impossible to interpolate: $N\ge4r-2$ excludes nonzero noise at every finite $\beta t\ne0$. The adjacent size boundary is attained at sufficiently high temperature. On five modes, the first loss of positivity occurs at an endpoint absent from the physical momentum grid. This gives a complete temperature-dependent minimum-support classification and explains why its boundary bath remains primitive (Theorem~\ref{thm:five} and Fig.~\ref{fig:fiveboundary}). A conserved occupation charge also quantifies the residual drift in one forbidden case.

The ordinary tensor-spin XX chain provides a second, distinct application. A local odd spin operator acquires a Jordan--Wigner string, and a periodic spin Gibbs state contains parity-conditioned fermionic sectors. The CAR theorem therefore does not settle the spin problem. We instead construct a positive local response from three conserved charges whose densities occupy at most eight spins. This excludes one- and two-neighbor-spin stationary noise at all finite nonzero inverse temperatures for even $N\ge2^{80}$, a conservative sufficient bound. An explicit benchmark gives even $N\ge56$ at $\beta=1/2$. The divergence of the optimal coefficient cost near infinite temperature is established only within this three-charge span.

\paragraph{Relation to earlier work.}
Strictly local Gibbs samplers exist for commuting local Hamiltonians~\cite[Section~IV and Lemma~11]{KastoryanoBrandao2016}; locality alone is therefore not an obstruction. When all jumps and the Lamb shift are confined to one boundary subsystem, Carlen, Huse, and Lebowitz~\cite[Theorem~1, Corollary~2, and Appendix~A]{Carlen2025} prove a Gibbs-state obstruction under local ergodicity and describe nonergodic fixed-point structures. Our constraints apply to distributed, overlapping jumps with arbitrary global coherent compensation. Tupkary and collaborators formulate local conservation and leading-order thermal population balance as a semidefinite problem~\cite{Tupkary2023}; Sarma and collaborators extend the consistency analysis to populations and coherences~\cite{Sarma2026}. These are weak-coupling accuracy conditions. Here the target equation is full exact stationarity, and the CAR structure reduces arbitrary local operator degree to two small Gram matrices.

Johnson, Ticozzi, and Viola~\cite{Johnson2016} distinguish invariance from stabilization for quasi-local frustration-free semigroups. Their noncommuting Gibbs examples concern particular finite neighborhoods; we impose neither frustration freeness nor stationarity of each local summand. Guo and collaborators~\cite{Guo2025} construct dynamics with prescribed stationary states, including dynamics beyond detailed balance. Their general construction does not guarantee the individual strict-support constraint studied here.

For fermions, covariance methods solve broad classes of quasi-free and quadratic Lindblad equations~\cite{BarthelZhang2022}, and translation-invariant quasi-free generators with finite-range couplings yield rational momentum-space covariance data for their unique steady state~\cite{ZhangBarthel2022}. Our necessity argument starts from arbitrary local operator degree and uses a one-mode flux identity instead of covariance closure. Fej\'er--Riesz factorization itself is classical~\cite{DritschelRovnyak2010}. The finite-support Fermi-sea obstruction of Zhang and Barthel~\cite[Proposition~9.2]{ZhangBarthel2024} and the spectral criterion of Tang, Barad, and Wen~\cite{Tang2026} concern ground-state preparation. Their target and locality hypotheses differ from faithful finite-temperature stationarity. Exact Gibbs samplers with spatially decaying tails~\cite{Chen2025exact,Chen2025nature} likewise address a different locality requirement: an exponentially small tail is not zero support outside an interval.

Both parts use the same established obstruction to coherent compensation: an observable commuting with the target detects dissipative changes that no Hamiltonian can cancel~\cite[Proposition~1 and Eq.~(13)]{Linowski2023}. Positive local response forms also connect to completely positive local passivity~\cite{Alhambra2019}. The specific contribution is the support classification and the conserved-charge certificates below. Section~\ref{sec:model} fixes the algebras and normalization; Sections~\ref{sec:CAR}--\ref{sec:five} prove the CAR results; Section~\ref{sec:spin} treats spins; and Section~\ref{sec:evidence} distinguishes analytic, computational, and formal evidence.

\section{Model, locality, and stationarity}\label{sec:model}
Set $\hbar=k_{\rm B}=1$. On the algebra of $d\times d$ complex matrices, use the Schr\"odinger-picture convention
\begin{align}
 \calL(\sigma)&=-\ii[K,\sigma]+\sum_\nu\Diss{V_\nu}(\sigma),\label{eq:GKSL}\\
 \Diss{V}(\sigma)&=V\sigma V^\dagger-\tfrac12\{V^\dagger V,\sigma\}.
\end{align}
The Hermitian $K$ is arbitrary unless stated otherwise; it need not equal the Hamiltonian defining the target Gibbs state. A support constraint means that there exists a representation in which \emph{each individual} $V_\nu$ belongs to the specified local algebra. Merely writing a jump as a sum of local operators does not satisfy this constraint. The number of jumps and their coefficients are otherwise unrestricted.

Let $\tau_d=d^{-1}\Tr$ and $v_\nu=V_\nu-\tau_d(V_\nu)I$. Centering changes only the coherent term and preserves support. The canonical noise rate is
\begin{equation}
 \Rnoise=\sum_\nu\HS{v_\nu}^{2},\qquad
 \HS{A}^{2}=\tau_d(A^\dagger A).
 \label{eq:rate}
\end{equation}
In finite dimension it is representation independent:
\begin{equation}
 \Rnoise=-d^{-2}\Tr_{\rm super}\calL.
 \label{eq:supertrace}
\end{equation}
Indeed, the superoperator trace of $X\mapsto AXB$ is $\Tr A\Tr B$, while a commutator has zero superoperator trace. Thus $\Rnoise=0$ means zero canonical dissipation, not necessarily a zero generator.

If $Q=Q^\dagger$ and $[Q,\rho]=0$, then
\begin{equation}
 \Tr\bigl(Q[-\ii K,\rho]\bigr)=0
 \label{eq:coherent}
\end{equation}
for every $K$. A positive bound on $\Tr(Q\calL(\rho))$ therefore tests exact stationarity even with global coherent compensation. Equation~\eqref{eq:coherent} is an exact-target statement. It supplies neither a finite-time bound under unrestricted $K$ nor a distance from $\rho$ to a stationary state without further control of the generator.

For the fermionic results, $c_x,c_x^\dagger$ obey the canonical anticommutation relations (CAR), with $x\in\mathbb Z/N\mathbb Z$. The Hilbert space is the full $2^N$-dimensional Fock space, not a fixed-number or parity sector. A length-$r$ interval is cyclic and contains at most $r$ consecutive modes. Its CAR algebra is generated by the creation and annihilation operators on those modes. Mixed-parity jumps are admitted as a larger mathematical test class; the constructed linear loss/gain baths themselves preserve parity covariance. For the spin results, the local algebra is instead the ordinary tensor-factor algebra on one spin or two neighbors, including the periodic bond. A Jordan--Wigner transformation does not preserve both of these support notions for arbitrary operators.

We call a dissipative generator reversible when its Heisenberg adjoint is self-adjoint in the indicated equilibrium inner product. We specify both
\begin{align}
 \langle X,Y\rangle_{\rho,\rm GNS}&=\Tr(\rho X^\dagger Y),\label{eq:inner}\\
 \langle X,Y\rangle_{\rho,\rm KMS}&=\Tr(\rho^{1/2}X^\dagger\rho^{1/2}Y).\label{eq:innerkms}
\end{align}
These are distinct detailed-balance conventions in general~\cite{FagnolaUmanita2010}. The constructed fermionic baths satisfy both with $K=0$. ``Primitive'' here means a unique faithful stationary state and convergence to it from every initial density matrix; nonzero noise alone need not be primitive.

\begin{table*}[t]
\centering\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}p{0.23\textwidth}p{0.21\textwidth}X p{0.13\textwidth}@{}}
\toprule
Target and algebra & Constraint on individual jumps & Conclusion and scope & Location\\
\midrule
Faithful, translation-invariant, number-conserving Gaussian state; full Fock CAR algebra & Arbitrary operators on at most $r$ consecutive modes & Exact feasibility criterion; a feasible target has a linear GNS- and KMS-symmetric realization. & Theorem~\ref{thm:CAR}\\
Hopping Gibbs state; same CAR algebra & Same interval constraint & $N\ge4r-2$ forbids noise for finite $\beta t\ne0$; high-temperature attainment at the adjacent size boundary. Complete five-mode classification and one residual bound. & Theorems~\ref{thm:threshold}--\ref{thm:five}; Proposition~\ref{prop:residual}\\
Periodic XX Gibbs state; tensor-spin algebra & Arbitrary one-spin or two-neighbor-spin operators & No stationary noise for even $N\ge2^{80}$ at all finite $\beta\ne0$; also for even $N\ge56$ at $\beta=1/2$. These are sufficient bounds. & Theorem~\ref{thm:spin}; Section~\ref{sec:benchmark}\\
Thermodynamic XX response & Witness restricted to $\operatorname{span}\{T_3,T_5,T_7\}$ & Optimal coefficient cost per positive response margin is asymptotic to $120960\beta^{-9}$ as $\beta\downarrow0$. & Theorem~\ref{thm:cost}\\
\bottomrule
\end{tabularx}
\caption{Results and their distinct locality assumptions. Every stationarity obstruction permits arbitrary global $K$. The final row concerns a fixed witness basis and thermodynamic response, rather than another finite-size support theorem.}\label{tab:scope}
\end{table*}

\section{Fermionic feasibility is positive interpolation}\label{sec:CAR}
Set $k_m=2\pi m/N$ and
\begin{equation}
 a_m=N^{-1/2}\sum_x e^{-\ii k_mx}c_x,\qquad n_m=a_m^\dagger a_m.
\end{equation}
A faithful, translation-invariant, number-conserving Gaussian target has the mode-product form
\begin{equation}
 \rho=\prod_{m=0}^{N-1}\bigl[(1-f_m)(I-n_m)+f_m n_m\bigr],
 \quad 0<f_m<1.
 \label{eq:target}
\end{equation}
No reflection symmetry of $f_m$ is assumed.

\begin{theorem}[Same-support feasibility]\label{thm:CAR}
Fix $1\le r\le N$ and the target~\eqref{eq:target}. The following are equivalent.
\begin{enumerate}
\item A generator~\eqref{eq:GKSL} with $\Rnoise>0$ fixes $\rho$, and every jump belongs to a cyclic CAR interval of length at most $r$.
\item There are real-valued trigonometric polynomials $A,B$, of degree at most $r-1$, nonnegative on the \emph{entire circle} and not both zero, such that
\begin{equation}
 (1-f_m)A(k_m)=f_mB(k_m)\quad(0\le m<N).
 \label{eq:balance}
\end{equation}
\item With $z_r(k)=(1,e^{\ii k},\ldots,e^{\ii(r-1)k})^{\mathsf T}$ and $\eta_m=f_m/(1-f_m)$, there are Hermitian $G_A,G_B\succeq0$ satisfying
\begin{align}
 \Tr G_A+\Tr G_B&=1,\label{eq:gram}\\
 z_r(k_m)^*G_Az_r(k_m)&=\eta_m z_r(k_m)^*G_Bz_r(k_m).
 \notag
\end{align}
\item A nonzero, translation-covariant linear loss/gain bath of the same support fixes $\rho$, with $K=0$, and is symmetric in both inner products~\eqref{eq:inner}--\eqref{eq:innerkms}.
\end{enumerate}
The original jumps in the first statement may be nonlinear, inhomogeneous, complex, and of mixed parity; $K$ may be global. The equivalence is for existence of nonzero noise, not for primitivity, gaps, or preservation of the original dynamics.
\end{theorem}

Item 3 is a finite semidefinite feasibility problem: the occupations $f_m$ are data, and the two $r\times r$ positive matrices are unknowns. The proof explains why this small problem also decides existence for nonlinear jumps. We first prove $1\Rightarrow2$ by taking occupation fluxes and retaining positivity of their local Gram forms. Factorization gives $2\Leftrightarrow3$ and constructs $2\Rightarrow4$; the implication $4\Rightarrow1$ is immediate.

\subsection{A one-mode identity without covariance closure}
Place a selected mode first in a Fock ordering. Write
\[
 \rho=\begin{pmatrix}1-f&0\\0&f\end{pmatrix}\otimes\sigma,
 \qquad V=\begin{pmatrix}A_0&B_0\\ C_0&D_0\end{pmatrix}.
\]
Direct block multiplication gives
\begin{equation}
 \Tr(n\Diss{V}(\rho))
 =(1-f)\Tr(\sigma C_0^\dagger C_0)-f\Tr(\sigma B_0^\dagger B_0).
 \label{eq:blockflux}
\end{equation}
For either $\epsilon=\pm1$, the same quantity is
\begin{align}
 &(1-f)\av{(aV-\epsilon Va)^\dagger(aV-\epsilon Va)}\notag\\
 &\hspace{1em}-f\av{(a^\dagger V-\epsilon Va^\dagger)^\dagger
 (a^\dagger V-\epsilon Va^\dagger)}.
 \label{eq:gradedflux}
\end{align}
The additional diagonal-block norms cancel because
$A_0-\epsilon D_0=-\epsilon(D_0-\epsilon A_0)$.
This identity uses expectations in the fixed full target; no momentum-dependent conditional state is introduced.

Let $\Pi$ be total parity and
$V_p=(V+(-1)^p\Pi V\Pi)/2$, $p=0,1$. Cross-parity terms in the flux vanish because $\rho$ and $n_m$ are even. For each component set
\begin{equation}
 u_x=c_xV_p-(-1)^pV_pc_x,\quad
 w_x=c_x^\dagger V_p-(-1)^pV_pc_x^\dagger.
 \label{eq:derivatives}
\end{equation}
These graded derivatives vanish outside the CAR support. This is the step that retains arbitrary operator degree.

Choose \emph{separate unwrapped coordinates} $j+s$, $0\le s<r$, for each supported jump, padding with zeros. A wrapping interval has these same local coordinates, not widely separated global labels. Summing~\eqref{eq:gradedflux} gives
\begin{align}
 A(k)&=\frac1N\sum_{\nu,p}\av{\Bigl|\sum_{s=0}^{r-1}e^{-\ii ks}u_{\nu,p,s}\Bigr|^2},\notag\\
 B(k)&=\frac1N\sum_{\nu,p}\av{\Bigl|\sum_{s=0}^{r-1}e^{\ii ks}w_{\nu,p,s}\Bigr|^2},
 \label{eq:polyrates}
\end{align}
where $|W|^2=W^\dagger W$. They are nonnegative on the entire circle and have degree at most $r-1$. At each physical momentum,
\begin{equation}
 \Tr(n_m\calL(\rho))=(1-f_m)A(k_m)-f_m B(k_m).
 \label{eq:flux}
\end{equation}
The coherent contribution vanishes by~\eqref{eq:coherent}. Stationarity gives~\eqref{eq:balance}.

If $A+B$ were identically zero, its circle average would give a sum of nonnegative derivative norms equal to zero. Faithfulness forces every derivative in~\eqref{eq:derivatives} to vanish as an operator. In a local Majorana basis, the graded commutator with one Majorana contracts precisely the Clifford monomials containing it. Distinct contracted monomials are linearly independent. Vanishing of all contractions therefore removes every nonempty monomial and leaves only the scalar. Thus $\Rnoise>0$ implies a nonzero pair. This proves necessity without assuming that the evolution preserves Gaussian states or parity.

\subsection{A reversible linear realization}
Scalar Fej\'er--Riesz factorization~\cite[Section~1]{DritschelRovnyak2010} gives
\begin{equation}
 A(k)=|u(e^{\ii k})|^2,\quad B(k)=|v(e^{\ii k})|^2,
 \quad \deg u,\deg v\le r-1.
 \label{eq:factor}
\end{equation}
Use all translates of
\begin{equation}
 V_j^- =\sum_{s=0}^{r-1}v_s c_{j+s},\qquad
 V_j^+ =\sum_{s=0}^{r-1}\overline{u_s}c_{j+s}^\dagger.
 \label{eq:localbath}
\end{equation}
The conjugation in the gain jump is needed for a target without reflection symmetry. Unitary Fourier mixing of each jump family gives the same dissipator as
\begin{equation}
 \sum_m\bigl[B(k_m)\Diss{a_m}+A(k_m)\Diss{a_m^\dagger}\bigr].
 \label{eq:modebath}
\end{equation}
Equation~\eqref{eq:balance} makes the full product state stationary. The local real-space summands need not separately fix it.

For completeness, $\rho^{-1}a_m\rho=\eta_m a_m$. The GNS adjoint of $X\mapsto a_m^\dagger Xa_m$ is therefore $X\mapsto\eta_m a_mXa_m^\dagger$. The anticommutator factors commute with $\rho$. Balance makes the Heisenberg generator GNS symmetric, and its modular covariance gives KMS symmetry as well. This checks the detailed-balance convention rather than inferring it from covariance stationarity.

Nonnegative polynomials are precisely positive Gram forms, by the same factorization. Conversely, any positive Gram form is a sum of squared polynomial moduli. Normalizing the sum of traces proves the equivalence with~\eqref{eq:gram}. Since $r\le N$,
\[
 \frac1N\sum_m z_r(k_m)z_r(k_m)^*=I_r;
\]
a nonzero positive Gram pair cannot vanish at every physical node. Hence the constructed generator has nonzero noise.

If $A(k_m),B(k_m)>0$ for all $m$, the bath is primitive. Its jump span contains all $a_m,a_m^\dagger$, whose generated algebra is the full matrix algebra. The faithful stationary-state dissipation identity forces a fixed observable to commute with every jump; it is thus scalar. Self-adjointness in the GNS inner product excludes nonzero imaginary eigenvalues. This also supplies attraction, consistently with the distinction between fixed points and irreducibility emphasized in Ref.~\cite{ZhangBarthel2024}.

\section{The sharp size boundary for hopping rings}\label{sec:hopping}
\begin{figure*}[t]
\centering\includegraphics[width=0.94\textwidth]{figures/c174_five_mode_boundary.pdf}
\caption{Why the five-mode support transition occurs. (a) The normalized affine interpolant $Q_a$ (the loss polynomial for $\beta t>0$) at three values of $a=2|\beta t|$. Dots mark the three physical cosine nodes. All sampled values remain positive, including at $a=3$, but the polynomial becomes negative near $x=-1$ when $a>a_*$. At $a=a_*$ its only zero is the unsampled endpoint $x=-1$, so every physical mode still has positive rates and the bath is primitive. (b) The exact minimum CAR interval length: filled points include the endpoint and open points exclude it. Curves illustrate the analytic formulas; the certified bracket in~\eqref{eq:rootbox}, not the plot, fixes the threshold.}\label{fig:fiveboundary}
\end{figure*}

Consider the periodic CAR Hamiltonian
\begin{equation}
 H_N=\mu\sum_x c_x^\dagger c_x
   +t\sum_x(c_x^\dagger c_{x+1}+c_{x+1}^\dagger c_x),
 \quad t\ne0,
 \label{eq:hopping}
\end{equation}
and $\rho_{N,\beta}=e^{-\beta H_N}/\Tr e^{-\beta H_N}$ at finite real $\beta\ne0$. Its occupations are
\begin{equation}
 f_m=\bigl[1+e^{\beta(\mu+2t\cos k_m)}\bigr]^{-1}.
\end{equation}
The finite-dimensional negative-temperature state is included. The sum convention in~\eqref{eq:hopping} also specifies the double-counted bond when $N=2$.

\begin{theorem}[Size obstruction and high-temperature attainment]\label{thm:threshold}
If $N\ge4r-2$, exact stationarity under jumps individually supported on CAR intervals of length at most $r$ forces $\Rnoise=0$, even with arbitrary global $K$.

For every fixed $r\ge2$, at $N=4r-3$ and all sufficiently small nonzero $|\beta|$, a primitive reversible translation-covariant bath of support $r$ fixes the target. More generally, for every fixed $N\ge2$ and fixed $\mu,t$ with $t\ne0$, the minimum possible largest support of a nonzero stationary bath at sufficiently small nonzero $|\beta|$ is
\begin{equation}
 r_{\min}(N)=\left\lfloor\frac{N+2}{4}\right\rfloor+1.
 \label{eq:rmin}
\end{equation}
A primitive reversible linear bath attains this value. The allowed high-temperature neighborhood can depend on $N$ and $t$.
\end{theorem}

\begin{proof}[Proof of the obstruction]
Reflect the feasible pair of Theorem~\ref{thm:CAR} under $k\mapsto-k$ and average. Because the occupations are even, balance is preserved. The resulting polynomials have the form $e^{-\beta\mu}P(\cos k)$ and $Q(\cos k)$, where $P,Q\ge0$ on $[-1,1]$ and their degrees are at most $d_0=r-1$. Put $a=2\beta t\ne0$. At every distinct cosine node,
\begin{equation}
 e^{ax}P(x)-Q(x)=0.
 \label{eq:expinterpolation}
\end{equation}
There are $M=\lfloor N/2\rfloor+1$ such nodes.

A nonzero expression in~\eqref{eq:expinterpolation} has at most $2d_0+1$ distinct real zeros. If $P\ne0$, its $(d_0+1)$st derivative is
$e^{ax}(\partial_x+a)^{d_0+1}P$, a nonzero polynomial of degree at most $d_0$ times $e^{ax}$. Rolle's theorem gives the bound. If $P=0$, the polynomial $Q$ gives the stronger bound $d_0$. Under $N\ge4r-2$, we have $M\ge2d_0+2$, a contradiction. Thus no nonzero feasible pair exists.
\end{proof}

The attaining construction uses exact positive rational interpolation of $e^{-ax}$ at the cosine nodes. Appendix~\ref{app:interpolation} gives a coalescing-node argument: after rescaling the nodes by $a$, the interpolation system tends to a nonsingular diagonal Pad\'e system, and its numerator and denominator tend uniformly to one on $[-1,1]$. Positivity for small $|a|$ and~\eqref{eq:localbath} give the primitive reversible bath. This use of multipoint interpolation belongs to a classical subject; see Baratchart, Saff, and Wielonsky~\cite{Baratchart1995}, particularly their treatment of real-node exponential interpolation and the differential operator $I+\partial_x$.

The threshold is sharp as a statement uniform over nonzero temperatures. It does not say that all smaller rings admit such a bath at every temperature. Nor is~\eqref{eq:rmin} a fixed-range scalable construction: its support grows approximately as $N/4$. The next section gives a complete temperature-dependent classification at one finite size.

\section{A complete five-mode support transition}\label{sec:five}
At $N=5$, the distinct cosine nodes are
\begin{equation}
 \ell=-\frac{1+\sqrt5}{4},\quad m=\frac{\sqrt5-1}{4},\quad u=1.
 \label{eq:nodes5}
\end{equation}
The discrete balance equations alone do not decide two-mode locality: their affine interpolants must also be nonnegative between these nodes and at $x=-1$, which is not a physical cosine node.

\begin{theorem}[Minimum support on five modes]\label{thm:five}
For the full-Fock hopping Gibbs state~\eqref{eq:hopping} with $N=5$, define $b_*=a_*/2$, where $a_*>0$ is the unique positive root of
\begin{equation}
 F(a)=(\sqrt5-2)e^{\sqrt5a/2}
       +4e^{-(5-\sqrt5)a/4}-(\sqrt5+2).
 \label{eq:F}
\end{equation}
The minimum largest CAR interval length of a nonzero stationary bath is
\begin{equation}
 r_{\min}=\begin{cases}
 1,&\beta t=0,\\
 2,&0<|\beta t|\le b_*,\\
 3,&|\beta t|>b_*.
 \end{cases}
 \label{eq:phase}
\end{equation}
Each minimum is attained by a primitive reversible linear bath with $K=0$. The boundary is included in the two-mode regime. It is independent of $\mu$, and
\begin{equation}
 b_*=1.202966341\ldots.
\end{equation}
\end{theorem}

First take $\beta t>0$ and put $a=2\beta t$. We use the normalization $P(1)=Q(1)=1$, with balance equations and physical rates
\begin{align*}
 P(x_i)&=e^{a(1-x_i)}Q(x_i),\quad x_i\in\{\ell,m,1\},\\
 A(k)&=e^{-\beta\mu-a}P(\cos k),\quad B(k)=Q(\cos k).
\end{align*}
This states the relative rescaling of the polynomial pair used in Section~\ref{sec:hopping}. Set $L=1-m$, $M=1-\ell$, $U=e^{aL}$, and $V=e^{aM}$. The affine interpolants are
\begin{align}
 P(x)&=1+p(x-1),& Q(x)&=1+q(x-1),\notag\\
 q&=\frac{(V-1)/M-(U-1)/L}{V-U},&
 p&=Uq+\frac{1-U}{L}.
 \label{eq:affine}
\end{align}
For all $a>0$, $p<0$ and $q>0$. Consequently $P$ is positive on $[-1,1]$, while $Q\ge0$ there exactly when $q\le1/2$, equivalently $F(a)\le0$. A nonzero feasible affine pair can be normalized at $x=1$: a common zero there would force both affine polynomials to be multiples of $1-x$, contradicting the different exponential ratios at the remaining nodes.

Now $F(0)=0$, $F'(0)=-5/2$, and $F''(a)>0$. Since $F(a)\to\infty$, it has exactly one positive root and has the required sign on either side. Exact rational exponential enclosures give $a_*\simeq2.405932683$; the full certified bracket is recorded in Appendix~\ref{app:fiveconstruct}, Eq.~\eqref{eq:rootbox}.
At the root, $Q(x)=(1+x)/2$, whose only zero is absent from the five-mode grid. Thus the modal rates remain positive and the boundary bath remains primitive. Negative $\beta t$ exchanges gain and loss with the appropriate chemical-potential scale; it does not shift the odd momentum grid by $\pi$.

Appendix~\ref{app:fiveconstruct} gives the explicit two-mode factors and a strictly positive quadratic construction for every $a\ge2$. Since $a_*>2$, these constructions cover all remaining temperatures with support three. Theorem~\ref{thm:threshold} excludes support one when $\beta t\ne0$, completing the classification.

\subsection{A quantitative obstruction beyond the transition}
The same flux cone admits a separating conserved charge with an intrinsic normalization.

\begin{proposition}[Five-mode residual]\label{prop:residual}
Take $N=5$, $t=1$, $\mu=0$, $\beta=3/2$, and
\begin{equation}
 Q=-\frac4{25}n_0+\frac{39}{200}(n_1+n_4)-\frac12(n_2+n_3).
 \label{eq:Q5}
\end{equation}
For arbitrary one- or two-neighbor-mode CAR jumps and arbitrary global $K$,
\begin{equation}
 \Tr(Q\calL(\rho))\ge\frac{27}{6250}\Rnoise,
 \qquad
 \norm{\calL(\rho)}_1\ge\frac{108}{19375}\Rnoise.
 \label{eq:residual5}
\end{equation}
\end{proposition}

The proof uses four rationally certified corner margins of the nonnegative affine cone, a lower bound $3/50$ on the smallest eigenvalue of the two-mode CAR restriction, and the Clifford gradient gap $2$ on all fifteen complex traceless directions. Their normalization factors are recorded in Appendix~\ref{app:Q5}. The trace-norm bound uses the spectral width $31/20$ of $Q$. It is an exact-target, five-mode statement; it is not an ordinary-spin inequality or a finite-time obstruction under unrestricted coherent control.

\section{An ordinary-spin obstruction}\label{sec:spin}
We now use the ordinary periodic tensor-spin XX Hamiltonian
\begin{equation}
 H_N=\frac12\sum_{x=0}^{N-1}(X_xX_{x+1}+Y_xY_{x+1}),
 \qquad N\text{ even}.
 \label{eq:XX}
\end{equation}
Its Gibbs target is
\[
 \rho_{N,\beta}=Z_{N,\beta}^{-1}e^{-\beta H_N},\qquad
 Z_{N,\beta}=\Tr(e^{-\beta H_N}),
\]
on the full tensor product $(\mathbb C^2)^{\otimes N}$, with cyclic spin indices. All inverse temperatures in this section use the energy normalization in~\eqref{eq:XX}. The charges below are familiar members of the local conservation-law hierarchy of the XY/XX chain; see Grabowski and Mathieu~\cite[Section~6]{Grabowski1995}. For odd $\ell$ define
\begin{equation}
 T_\ell=-\frac12\sum_x\left(
 X_x\prod_{j=1}^{\ell-1}Z_{x+j}X_{x+\ell}
 +Y_x\prod_{j=1}^{\ell-1}Z_{x+j}Y_{x+\ell}\right).
 \label{eq:charges}
\end{equation}
The displayed cyclic spin operators commute with $H_N$. Our witnesses use only $T_3,T_5,T_7$, whose densities occupy four, six, and eight spins respectively. The witness $Q_N$ is an extensive sum of these bounded-support densities. We seek a combination $Q_N$ whose expectation increases under every nontrivial allowed local dissipator at the target. Since $Q_N$ commutes with the Gibbs state, a coherent term cannot cancel that increase. The response matrix below tests this condition for all complex jump coefficients at once.

\begin{theorem}[Fixed witness space and a common sufficient cutoff]\label{thm:spin}
For every even $N\ge2^{80}$ and every finite real $\beta\ne0$, a generator with individual jumps supported on one spin or two neighboring spins satisfies
\begin{equation}
 \calL(\rho_{N,\beta})=0\quad\Longrightarrow\quad\Rnoise=0.
 \label{eq:spinrigid}
\end{equation}
Jumps may be arbitrary complex operators, inhomogeneous, mixed parity, and dependent on $N,\beta$; $K$ may be arbitrary and global. For $\beta>0$ there are real analytic coefficients $c_\ell(\beta)$ such that
\begin{equation}
 Q_N(\beta)=c_3T_3+c_5T_5+c_7T_7,
 \qquad
 \Tr(Q_N(\beta)\calL(\rho_{N,\beta}))\ge2\Rnoise.
 \label{eq:spinmargin}
\end{equation}
The coefficients are not uniformly bounded as $\beta\downarrow0$.
\end{theorem}

The cutoff $2^{80}$ is a sufficient proof bound, not a sharp or experimentally feasible threshold. Exactly $\beta=0$ admits local depolarization. The theorem is specific to the integrable XX family and two-neighbor-spin jumps; the arbitrary-$r$ CAR theorem cannot extend it by a change of notation.

The proof has three separate tasks. First, compute the quadratic response to an arbitrary complex two-spin jump and find response coordinates with a positive margin (Appendix~\ref{app:response}). Second, prove that a combination of $T_3,T_5,T_7$ realizes those coordinates at every positive temperature (Appendix~\ref{app:certificate}). Third, bound the change from the infinite Gaussian reference to the actual finite spin Gibbs state (Appendix~\ref{app:transfer}). The last task is what requires the uniform volume cutoff; determinant positivity alone is not a finite-ring theorem.

\subsection{The full complex response}
Define the infinite-reference moments
\begin{equation}
 g_j(\beta)=\frac1{2\pi}\int_0^{2\pi}
       \frac{\cos(jk)}{1+e^{2\beta\cos k}}\,dk,\qquad\gamma=g_1.
 \label{eq:gj}
\end{equation}
For even $m>0$, put
\begin{equation}
 s_m=\sum_{\substack{1\le j<m\\j\ {\mathrm{odd}}}}g_jg_{m-j},\qquad
 C_\ell=8\ell\gamma g_\ell-4(s_{\ell-1}+s_{\ell+1}).
 \label{eq:Cl}
\end{equation}
In a two-spin Pauli basis normalized by $\Tr(F_a^\dagger F_b)/4=\delta_{ab}$, the response to $\sum c_\ell T_\ell$ is a Hermitian $15\times15$ matrix $M_\beta(\mathbf c)$. All fifteen \emph{complex} directions are included. The thermodynamic form is defined by a finite sum of overlapping charge densities in Appendix~\ref{app:response}; it uses no infinite extensive trace. It depends only on
\begin{equation}
 S=\sum_\ell c_\ell g_\ell,\quad
 T=\sum_\ell c_\ell\ell g_\ell,\quad
 U=\sum_\ell c_\ell C_\ell.
 \label{eq:STU}
\end{equation}
Appendix~\ref{app:response} displays its two odd four-dimensional blocks and its remaining blocks. At $(S,T,U)=(1,1,0)$ its smallest eigenvalue is strictly greater than $20/9$, since $|\gamma|\le1/\pi<1/3$.

Let $R(\beta)$ have columns $(g_\ell,\ell g_\ell,C_\ell)^{\mathsf T}$ for $\ell=3,5,7$. Set
$(a,b,c,d)=(-g_1,g_3,-g_5,g_7)$. Then
\begin{align}
 \det R&=8D,\notag\\
 D&=a^2cd-4ab^2d+2abc^2+b^3c+2b^3d-2b^2c^2.
 \label{eq:detD}
\end{align}
A computer-assisted analytic certificate proves $D>0$ for every $\beta>0$: rational Taylor bounds cover $0<\beta\le1/4$; exact interval moments, Bernstein coefficients, and analytic interpolation remainders cover $[1/4,128]$; explicit cold-endpoint bounds cover $\beta\ge128$. This is not positivity inferred from a finite grid of numerical samples. The coefficients in~\eqref{eq:spinmargin} are exactly
$\mathbf c_*(\beta)=R(\beta)^{-1}(1,1,0)^{\mathsf T}$.

\subsection{The physical finite-ring bridge}
In spin parity sector $P=p$, the closing fermionic hopping sign is $-p$. The physical Gibbs state is a positive mixture, with its actual partition-function weights, of the two correctly parity-conditioned Gaussian reference states. The conditioned states are not Gaussian. For even $N$, the conditioning probability is at least $1/2$ in both physical twists: one grid has two zero modes, and the other has filled-sea parity matching $p$.

Appendix~\ref{app:transfer} controls the difference between the infinite response and each physical sector. At high temperature, Fourier alias and parity bounds overcome the diverging coefficients. In the middle range, a count of thermally soft modes bounds complementary covariance Pfaffians. At low temperature, Wick expansion is applied to each Fourier Fock configuration \emph{before averaging}, giving a contraction-error budget $5/\beta+144/N$. For $N\ge2^{80}$, the three bounds are all below $2/9$. Subtracting from the reference margin leaves~\eqref{eq:spinmargin}. The coherent term vanishes by~\eqref{eq:coherent}; positivity prevents cancellation among supported dissipators. Conjugation by the product of $Z$ on one sublattice sends $H_N$ to $-H_N$, giving negative $\beta$.

\subsection{A smaller-volume benchmark and local cooling}\label{sec:benchmark}
A separate explicit certificate is much better at one temperature. At $\beta=1/2$, every even $N\ge56$ obeys~\eqref{eq:spinmargin} with
\begin{equation}
 Q_N=-190524\,T_3-16082283\,T_5-334216140\,T_7.
 \label{eq:benchmark}
\end{equation}
The coefficients are large, so this is not a practical normalized-margin claim. The benchmark's moment enclosures and finite-size estimates are supplied with the response certificate.

Local energy extraction nevertheless occurs there. On a neighboring pair let
$|+\rangle=(|01\rangle+|10\rangle)/\sqrt2$ and
$|-\rangle=(-|01\rangle+|10\rangle)/\sqrt2$. The channel with Kraus operators
\begin{equation}
 E_0=I-\frac23|+\rangle\langle+|,\qquad
 E_1=\frac{2\sqrt2}{3}|-\rangle\langle+|
 \label{eq:cooling}
\end{equation}
lowers $\Tr(H_N\rho)$ by more than $1/8$ at that target. Thus the obstruction is not simply local passivity of the energy. The conserved charge, rather than $H_N$, separates the local dissipative cone. This channel is not a thermalizer, and its energy change alone is not a heat, work, or implementation-cost accounting. Appendix~\ref{app:benchmark} records the comparison.

\subsection{The optimal hot coefficient cost in this span}
For real $\mathbf c=(c_3,c_5,c_7)$, define
\begin{equation}
 B(\mathbf c)=|c_3|+|c_5|+|c_7|,\qquad
 \lambda_\beta(\mathbf c)=\lambda_{\min}(M_\beta(\mathbf c)).
\end{equation}
These refer to the infinite-reference full response and the \emph{specified charge basis}.
The ratio $B/\lambda_\beta$ is unchanged by a positive rescaling of the charge. It therefore measures the conditioning of a certificate in this basis, rather than rewarding an arbitrarily large overall witness amplitude.

\begin{theorem}[Sharp coefficient cost]\label{thm:cost}
For all sufficiently small positive $\beta$ the positive-response cone is nonempty, and
\begin{equation}
 \lim_{\beta\downarrow0}\beta^9
 \inf_{\lambda_\beta(\mathbf c)>0}
       \frac{B(\mathbf c)}{\lambda_\beta(\mathbf c)}=120960.
 \label{eq:cost}
\end{equation}
The infimum permits arbitrary temperature-dependent, divergent coefficients.
\end{theorem}

The normalization $\mathbf c_*$ has leading terms
\begin{equation}
 (c_{*,3},c_{*,5},c_{*,7})\sim
 (-4896\beta^{-5},-97920\beta^{-7},-483840\beta^{-9}),
 \label{eq:hotcoeff}
\end{equation}
and its true full response margin tends to $4$, attaining~\eqref{eq:cost}. The lower bound uses an exact inverse row and necessary positivity constraints, rather than assuming bounded response coordinates; Appendix~\ref{app:cost} gives the uniform argument. This result does not optimize over other eight-spin observables, larger charge spans, finite-volume margins, or measurement protocols. In particular, it is not an experimental shot-cost lower bound.

\section{Discussion and evidence}\label{sec:evidence}
\subsection{Consequences of strict support}
Theorem~\ref{thm:CAR} characterizes support feasibility for the stated faithful Gaussian targets even when the admitted jumps are nonlinear. A feasible target always has a reversible linear realization at the same allowed support. This does not identify the original generator, its mixing rate, or its fixed-point algebra. It shows why arbitrary operator degree gives no advantage for this particular existence question.

The hopping result is sensitive to exactness: for every fixed support $r$, sufficiently large rings exclude nonzero stationary noise at any finite $\beta t\ne0$, however close the target is to infinite temperature. At $\beta=0$, on-site noise is feasible. The theorem supplies no lower bound on the accuracy of approximate samplers and does not exclude spatially decaying jump tails. The high-temperature construction is likewise a finite-size result; its minimum support grows approximately as $N/4$.

The spin theorem addresses a different local algebra. Its contribution is a fixed space of bounded-support charge densities that gives a positive response to every complex two-spin jump, together with a transfer to the physical finite ring. The all-temperature cutoff $2^{80}$ is a sufficient uniform proof bound. The separate $N\ge56$ benchmark establishes a smaller sufficient volume at one temperature; neither number is asserted optimal. The energy-lowering channel there explains why a conserved observable other than the Hamiltonian is needed.

The coefficient optimum quantifies conditioning only in the normalized basis $(T_3,T_5,T_7)$ and for the thermodynamic response. It does not optimize over all eight-spin observables or quantify a measurement protocol. Larger-support spin jumps, odd rings, and a general nonintegrable extension remain open in this work. The coherent-cancellation argument applies exactly at the target; unrestricted $K$ prevents inferring a uniform neighborhood or finite-time statement from it alone. Zero-temperature nonfaithful targets are outside the Gaussian theorem's assumptions.

\subsection{Proofs, computation, and formal scope}
The CAR criterion, hopping threshold and construction, and five-mode classification have analytic proofs. Exact rational calculations certify the displayed numerical boundary and residual constants. The ordinary-spin theorem combines a symbolic local-response calculation, analytic moment and remainder bounds, exact interval certificates, and a physical finite-ring argument. The proof obligations are separated in Appendix~\ref{app:evidence}. In particular, the continuous-temperature result uses an interpolation remainder between sample nodes; it is not inferred from a numerical temperature scan.

The accompanying verification record distinguishes fresh executions in this review from supplied records. Eleven retained checkers passed, including independent regeneration of all 10,388 compact-interval moment enclosures and all 53 Bernstein panels. An additional independent complex four-mode calculation checks the gain convention, full generator equality, and both weighted-adjoint identities. Floating-point matrix controls are convention checks; they do not replace analytic or exact-arithmetic arguments. No scientific strengthening is introduced by these replays.

Lean~4 and mathlib~\cite{Lean4,Mathlib} provide partial formal evidence. The supplied 66-module historical supplement remains external evidence, while exactly two separate current-toolchain modules have qualified local acceptance for actual two-mode CAR/parity and graded-gradient algebra. Neither packet proves a complete main physical theorem. The physical response identification, analytic enclosures, and finite-ring transfer have written arguments here but are not thereby Lean formalized. No Lean rebuild or combined 68-module acceptance is claimed in this review. Appendix~\ref{app:evidence} and the verification companion specify the boundaries.

\subsection{Contributions and responsibility}
Mark Gladden directed and orchestrated the AbPh research workflow through EQP AI. OpenAI models contributed to hypothesis generation, derivations, proof drafts, programming, literature comparison, criticism, scoped formalization, and writing. The internal development and review passes were AI-assisted controls, not external human peer review. Mark Gladden is responsible for the claims and release. This article reorganizes established findings; independent specialist assessment remains valuable, especially for the physical-response and finite-volume identifications.

\clearpage\onecolumn
\appendix
\numberwithin{equation}{section}
\section{The high-temperature interpolation construction}\label{app:interpolation}
Here we prove the attainment assertion in Theorem~\ref{thm:threshold}. Put $d=r-1$ and let $x_0,\ldots,x_{2d}$ be distinct points of $[-1,1]$. We seek real polynomials $P_a,Q_a$ of degree at most $d$ such that
\begin{equation}
 P_a(x_i)=e^{-ax_i}Q_a(x_i),\qquad P_a(x)>0,\ Q_a(x)>0\quad(-1\le x\le1),
 \label{eq:interpgoal}
\end{equation}
for all sufficiently small $|a|$. Fewer prescribed points may be supplemented by arbitrary distinct points. The case $d=0$ is immediate.

Set $z_i=-ax_i$. Seek $p_a,q_a$ of degree at most $d$, normalized by $q_a(0)=1$, with $e^{z_i}q_a(z_i)-p_a(z_i)=0$. Ordinary point equations coalesce at $a=0$; replace them by the Newton divided differences of orders $0,\ldots,2d$. Divided differences of an entire function have analytic continuations when their nodes coincide. Thus the resulting square linear system has coefficients analytic in $a$. At $a=0$ its equations prescribe that the Taylor coefficients of $e^zq_0(z)-p_0(z)$ through order $2d$ vanish.

To see that this limiting system is nonsingular, consider its homogeneous version. Write $q(z)=\sum_{l=1}^dq_lz^l$, because the constant coefficient is zero. For $j=d+1,\ldots,2d$, the high Taylor equations are
\begin{equation}
 \sum_{l=1}^d\frac{q_l}{(j-l)!}=0.
\end{equation}
After multiplication by $j!$, the polynomial $\sum_{l=1}^d q_l(j)_l$ has the $d$ roots $d+1,\ldots,2d$ and the additional root $0$. Its degree is at most $d$, so it vanishes identically; the falling factorials are linearly independent. Hence $q=0$, and the lower equations give $p=0$. The inhomogeneous system therefore has a unique real solution for small real $a$, continuously depending on $a$, with $p_0(0)=q_0(0)=1$.

Now put $P_a(x)=p_a(-ax)$ and $Q_a(x)=q_a(-ax)$. Uniformly on $[-1,1]$, both tend to one as $a\to0$. They are therefore strictly positive there for sufficiently small $|a|$, proving~\eqref{eq:interpgoal}. This is the local coalescing-node rational-interpolation mechanism; related exponential interpolation and its degree/zero-count properties are studied in Ref.~\cite{Baratchart1995}. No uniform lower bound on the allowed temperature interval as the number of nodes grows is asserted.

For the hopping state, take $a=2\beta t$, $A(k)=e^{-\beta\mu}P_a(\cos k)$ and $B(k)=Q_a(\cos k)$. There are $M_N=\lfloor N/2\rfloor+1$ distinct cosine values. Thus $M_N\le2r-1$ suffices, at sufficiently high temperature, for positive trigonometric interpolants of degree at most $r-1$. The scalar Fej\'er--Riesz theorem factors them into squared moduli of length-$r$ polynomials~\cite{DritschelRovnyak2010}; Theorem~\ref{thm:CAR} then supplies a primitive GNS- and KMS-symmetric bath. When $N=4r-3$, $M_N=2r-1$, proving attainment at the size boundary. More generally, the smallest integer satisfying $M_N\le2r-1$ is $\lfloor(N+2)/4\rfloor+1$, as claimed. The lower bound comes from the zero-count proof in Section~\ref{sec:hopping}, not from a dimension count alone.

\section{Explicit baths for the five-mode transition}\label{app:fiveconstruct}
Write
\begin{equation}
 s=\sqrt5,\quad \ell=-\frac{1+s}{4},\quad m=\frac{s-1}{4},\quad
 L=1-m,\quad M=1-\ell,\quad a=2|\beta t|.
\end{equation}
At $a=0$, constant gain and loss spectra provide an on-site primitive bath. We henceforth take $a>0$.

\subsection{Two-site construction, including the boundary}
Put $U=e^{aL}$ and $V=e^{aM}$. The normalized affine interpolants are
\begin{align}
 P(x)&=1+p(x-1),& Q(x)&=1+q(x-1),\\
 q&=\frac{(V-1)/M-(U-1)/L}{V-U},&
 p&=Uq+\frac{1-U}{L}.
 \label{eq:affinepq}
\end{align}
They obey $P(1)=Q(1)=1$, $P(m)=UQ(m)$, and $P(\ell)=VQ(\ell)$. Strict convexity of the exponential gives $p<0<q$. Thus $P$ is positive on $[-1,1]$, and $Q$ is nonnegative there exactly when $q\le1/2$. Substitution in~\eqref{eq:affinepq} gives the threshold function of Theorem~\ref{thm:five}; equivalently,
\begin{equation}
 2q-1=\frac{\sqrt5\,e^{aL}}{5(V-U)}
 \left[(\sqrt5-2)e^{\sqrt5 a/2}+4e^{-La}-(\sqrt5+2)\right].
 \label{eq:qF}
\end{equation}
Its prefactor is positive. The function in brackets is strictly convex, is zero at $0$, has derivative $-5/2$ there, and tends to infinity. It therefore has exactly one positive root $a_*$. Exact rational enclosures of $\sqrt5$ and of the exponential establish
\begin{equation}
 2.405932682990817172679513<a_*<2.405932682990817172679514.
 \label{eq:rootbox}
\end{equation}

Define real coefficients
\begin{equation}
 u_0=\frac{1+\sqrt{1-2p}}2,\quad u_1=\frac{1-\sqrt{1-2p}}2,
 \qquad
 v_0=\frac{1+\sqrt{1-2q}}2,\quad v_1=\frac{1-\sqrt{1-2q}}2.
\end{equation}
Then $|u_0+u_1e^{\ii k}|^2=P(\cos k)$ and $|v_0+v_1e^{\ii k}|^2=Q(\cos k)$. For $\beta t>0$, set $C=e^{-\beta\mu-a}$ and take all translates of
\begin{equation}
 V_j^- =v_0c_j+v_1c_{j+1},\qquad
 V_j^+ =\sqrt C\,(u_0c_j^\dagger+u_1c_{j+1}^\dagger).
 \label{eq:twositebath}
\end{equation}
The gain/loss ratio is exactly $e^{-\beta\mu-a\cos k}$ on the five physical modes. At $a=a_*$, $Q(x)=(1+x)/2$ vanishes only at $x=-1$, which is not a cosine value of this odd ring. Every physical mode still has positive gain and loss, so the boundary bath is primitive. For $\beta t<0$, use $A=e^{-\beta\mu+a}Q$ and $B=P$, exchanging gain and loss factors. This is not a shift of the odd momentum grid by $\pi$.

\subsection{A positive three-site construction on the remaining range}
It suffices to construct a bath for $a\ge2$, since $a_*>2$ and the preceding construction already covers $0<a\le a_*$. For this paragraph redefine
\begin{equation}
 W=m-\ell=\frac{\sqrt5}{2},\quad U=e^{aL},\quad V=e^{aW},\quad
 h=\frac{L^2}{M^2}=\frac{7-3\sqrt5}{2},\quad
 k=\frac{W^2}{M^2}=\frac{3-\sqrt5}{2}.
\end{equation}
Set
\begin{align}
 D_0&=hV+(1-h)U^{-1}-1,\\
 \delta&=\frac{W^2-(M^2-L^2)U^{-1}}{D_0},\\
 \alpha&=\frac{(V-U^{-1})\delta}{M^2}-U^{-1},\\
 \epsilon&=\frac{M^2+\delta}{U\alpha}.
 \label{eq:threeparameters}
\end{align}
The cubic Taylor lower bounds at $a=2$ give
\begin{equation}
 \sum_{j=0}^3\frac{(2L)^j}{j!}-\frac1k=\frac{119-47\sqrt5}{12}>0,
 \qquad
 \sum_{j=0}^3\frac{(2W)^j}{j!}-\frac1h=\frac{\sqrt5}{3}>0.
\end{equation}
Consequently $U>1/k>\sqrt5$, $V>1/h$, $D_0>0$, and $\delta>0$. Direct simplification gives
$\alpha D_0=V(k-U^{-1})+(1-k)U^{-1}>0$, so $\alpha,\epsilon>0$ as well. The quadratics
\begin{equation}
 Q_3(x)=(x-\ell)^2+\delta,\qquad P_3(x)=\alpha[(1-x)^2+\epsilon]
\end{equation}
are strictly positive on the full real line and satisfy
\begin{equation}
 P_3(m)=Q_3(m),\quad P_3(1)=U^{-1}Q_3(1),\quad
 P_3(\ell)=VQ_3(\ell).
\end{equation}
For $\beta t>0$, use $A=C P_3$, $B=Q_3$, with $C=e^{-\beta\mu-am}$. A sum-of-squares factorization is supplied by the two loss coefficient vectors
\begin{equation}
 (1/2,-\ell,1/2),\qquad (0,\sqrt\delta,0),
\end{equation}
and the two gain vectors
\begin{equation}
 \sqrt{C\alpha}\,(1/2,-1,1/2),\qquad (0,\sqrt{C\alpha\epsilon},0).
\end{equation}
All translates are included, on cyclic three-mode CAR intervals. The middle-site factors carry the constant squares. For $\beta t<0$, exchange the roles of $P_3,Q_3$ and take $A=e^{-\beta\mu+am}Q_3$, $B=P_3$. These constructions have positive rates on all physical modes and hence are primitive. They complete the upper bound $r_{\min}\le3$ for every finite temperature, rather than extrapolating a numerical feasibility calculation.

\section{The quantitative five-mode certificate}\label{app:Q5}
We prove Proposition~\ref{prop:residual} with the normalization of Section~\ref{sec:model}. Let $\ell,m,1$ be the cosine nodes in~\eqref{eq:nodes5}, and put $f_x=(1+e^{3x})^{-1}$. For each centered jump, split its even and odd parts and use the graded derivatives in the proof of Theorem~\ref{thm:CAR}. The expectation of the even observable $Q$ contains no mixed-parity cross term. The combined gain/loss polynomials are nonnegative trigonometric polynomials of degree at most one. Since the weights and occupations are reflection symmetric, their even parts suffice and can be written
\begin{equation}
 A(x)=a_+(1+x)+a_-(1-x),\qquad
 B(x)=b_+(1+x)+b_-(1-x),\qquad a_\pm,b_\pm\ge0.
\end{equation}
The grouped weights, including the degeneracy of $\ell,m$, are
\begin{equation}
 (w_\ell,w_m,w_1)=(-1,39/100,-4/25).
\end{equation}
Consequently the response is a nonnegative linear combination of the four numbers
\begin{equation}
 G_\pm=\sum_x w_x(1-f_x)(1\pm x),\qquad
 L_\pm=-\sum_x w_xf_x(1\pm x).
\end{equation}
Every one is strictly greater than $9/200$. Table~\ref{tab:fivecert} records enclosing decimals, whose endpoints are rationals and whose certification uses no floating-point inequality decisions.

\begin{table}[ht]
\centering
\caption{Rational enclosures used in the five-mode proof. Each displayed open interval strictly contains the exact quantity. The corner margins are not eigenvalues of the full dissipative response matrix.}
\label{tab:fivecert}
\begin{tabular}{lll}\toprule
Quantity & Lower endpoint & Upper endpoint\\\midrule
$G_-$ & $0.046307473454$ & $0.046307473455$\\
$G_+$ & $0.045454469749$ & $0.045454469750$\\
$L_-$ & $1.585841095635$ & $1.585841095636$\\
$L_+$ & $0.045920847568$ & $0.045920847569$\\
$\eta_+$ & $0.237620312050$ & $0.237620312051$\\
$\eta_-$ & $0.743262311203$ & $0.743262311204$\\
$m_R$ & $0.061006089726$ & $0.061006089727$\\\bottomrule
\end{tabular}
\end{table}

To pass from this cone margin to the intrinsic noise strength, restrict the faithful Gaussian state to a two-mode \emph{CAR} interval. Its covariance eigenvalues are
\begin{equation}
 \eta_\pm=g_0\pm g_1,\qquad
 g_0=\frac{2f_\ell+2f_m+f_1}{5},\quad
 g_1=\frac{2\ell f_\ell+2m f_m+f_1}{5}.
\end{equation}
The smallest eigenvalue of that four-dimensional density matrix is
$m_R=\eta_+(1-\eta_-)>3/50$. Hence, for every operator $W$ in this interval,
\begin{equation}
 \av{W^\dagger W}\ge4m_R\HS{W}^2.
 \label{eq:localfaithfulness}
\end{equation}
The statement uses the restriction to the CAR algebra, including at the cyclic seam; it is not an assertion about the ordinary two-spin partial trace of an odd Jordan--Wigner word.

Let $\gamma_1,\ldots,\gamma_4$ be unit Majoranas. The monomials
$F_S=\ii^{|S|(|S|-1)/2}\prod_{j\in S}\gamma_j$, with increasing product order, are orthonormal for normalized trace. For $V=\sum_{S\ne\varnothing}v_SF_S$, the sum of the squared normalized norms of its creation and annihilation graded derivatives is
\begin{equation}
 \sum_s\bigl(\HS{u_s}^2+\HS{w_s}^2\bigr)
   =\sum_{S\ne\varnothing}2|S|\,|v_S|^2
   \ge2\HS{V}^2.
 \label{eq:gradient}
\end{equation}
Orthogonality removes all cross terms; the identity holds for arbitrary complex coefficients. The same bound covers a one-mode jump by embedding it into the pair. The $1/N=1/5$ normalization in the mode flux, followed by~\eqref{eq:localfaithfulness}--\eqref{eq:gradient} and summation over jumps, gives
\begin{equation}
 A_0+B_0\ge\frac{8m_R}{5}\Rnoise\ge\frac{12}{125}\Rnoise.
\end{equation}
Here $A_0=a_++a_-$ and $B_0=b_++b_-$ are the constant Fourier coefficients. Multiplication by the corner margin $9/200$ proves the first inequality in~\eqref{eq:residual5}. The coherent contribution vanishes because $Q$ commutes with $\rho$.

The spectrum of $Q$ lies between $-29/25$ and $39/100$. Since $\calL(\rho)$ is traceless,
\begin{equation}
 \Tr(Q\calL(\rho))
 =\Tr\left[(Q+77I/200)\calL(\rho)\right]
 \le\frac{31}{40}\norm{\calL(\rho)}_1.
\end{equation}
This yields $108/19375$ in the trace-norm bound. The exact checker encloses $\sqrt5$ with denominator $10^{65}$, uses a degree-120 exponential Taylor polynomial with a geometric remainder bound, and uses reciprocal intervals for negative arguments. Its separate Clifford checker enumerates all fifteen complex traceless directions. Dense $32\times32$ calculations test every neighboring CAR pair, mixed parity, and global coherent controls, but are corroboration rather than the proof of the constants above.

\section{The full spin response and a finite-volume benchmark}\label{app:response}
\subsection{Definition and block decomposition}
Let $F_a$ run through the fifteen nonidentity two-spin Pauli words, with $\Tr(F_aF_b)/4=\delta_{ab}$. Write $q_{\ell,x}$ for the local density in~\eqref{eq:charges}, so $T_\ell=\sum_xq_{\ell,x}$ at finite volume. Let $\omega_\beta$ denote the infinite reference expectation: words odd under global spin parity have zero expectation, and parity-even words are evaluated through their local Jordan--Wigner representation in the half-filled Gaussian state with moments~\eqref{eq:gj}. For a jump on sites $0,1$, define the Hermitian response matrix by the finite sum
\begin{equation}
 (M_\beta(\mathbf c))_{ab}
 =\sum_{\ell\in\{3,5,7\}}c_\ell\sum_{x=-\ell}^{1}
 \omega_\beta\!\left(F_aq_{\ell,x}F_b-
 \tfrac12\{F_aF_b,q_{\ell,x}\}\right).
 \label{eq:response-definition}
\end{equation}
Disjoint translated densities cancel identically before any expectation is taken. Thus~\eqref{eq:response-definition} requires neither an infinite extensive observable nor a global trace. On the finite rings used below ($N>16$), the same local sum evaluated in $\rho_{N,\beta}$ defines $M_{N,\beta}(\mathbf c)$. With $Q_N(\mathbf c)=\sum_{\ell\in\{3,5,7\}}c_\ell T_\ell$, it satisfies
\[
 \Tr\bigl(Q_N(\mathbf c)\Diss{V}(\rho_{N,\beta})\bigr)
 =\mathbf v^\dagger M_{N,\beta}(\mathbf c)\mathbf v,
 \qquad V=\sum_av_aF_a.
\]
The transfer between the two expectations is proved separately in Appendix~\ref{app:transfer}.

Off-block entries vanish by the parity, spin-rotation, and real-reflection symmetries. Let $(D_{\rm ph})_{aa}=\ii^{\#Y(F_a)\bmod2}$. The blocks below belong to $D_{\rm ph}^\dagger M_\beta D_{\rm ph}$, with transformed coefficient vector $\mathbf w=D_{\rm ph}^\dagger\mathbf v$. This unitary change preserves the spectrum on the full complex coefficient space. The two identical odd blocks, in the orders $(IX,XI,YZ,ZY)$ and $(IY,XZ,YI,ZX)$, are
\begin{equation}
 O=\begin{pmatrix}
 4T&U&U&E\\ U&4T&E&U\\ U&E&4T&U\\ E&U&U&4T
 \end{pmatrix},\qquad E=4\gamma U-16\gamma^2T.
 \label{eq:oddblock}
\end{equation}
The remaining blocks, in the orders $(IZ,XY,YX,ZI)$ and $(XX,YY,ZZ)$, are
\begin{equation}
 8S\begin{pmatrix}
 1&\gamma&-\gamma&0\\ \gamma&1&0&-\gamma\\-\gamma&0&1&\gamma\\0&-\gamma&\gamma&1
 \end{pmatrix},\qquad
 8S\begin{pmatrix}1&0&-2\gamma\\0&1&-2\gamma\\-2\gamma&-2\gamma&2\end{pmatrix}.
 \label{eq:evenblocks}
\end{equation}
The spectra are, respectively,
\begin{align}
 &4T+E+2U,\quad4T+E-2U,\quad4T-E\quad\text{(twice)},\\
 &8S\quad\text{(twice)},\quad8S(1+2\gamma),\quad8S(1-2\gamma),\\
 &8S,\quad S\bigl(12\pm4\sqrt{1+32\gamma^2}\bigr).
 \label{eq:responsespectra}
\end{align}
At $(S,T,U)=(1,1,0)$ and $|\gamma|<1/3$, these are all greater than $20/9$. For the last pair, the weaker endpoint value $12-(4/3)\sqrt{41}$ already exceeds $20/9$. This checks the full complex matrix, not merely the fifteen real Pauli rays.

\subsection{Pauli and Wick derivation}
For a Pauli term $q$ in a charge density, let $s_a,s_b\in\{1,-1\}$ be its commutation signs with $F_a,F_b$. Exact multiplication gives
\begin{equation}
 F_aqF_b-\tfrac12(F_aF_bq+qF_aF_b)
   =\left[s_b-\frac{1+s_as_b}{2}\right]F_aF_bq.
 \label{eq:Paulisign}
\end{equation}
Only after this product is formed is the resulting even word converted to Majoranas. This order retains the Jordan--Wigner prefix of every odd local spin operator. With $c_j=Z_{<j}(X_j+\ii Y_j)/2$, the unequal-site contractions are
\begin{equation}
 \langle\gamma_{i,0}\gamma_{j,1}\rangle=\ii(\delta_{ij}-2g_{j-i}),\qquad
 \langle\gamma_{i,1}\gamma_{j,0}\rangle=-\ii(\delta_{ij}-2g_{j-i}),
\end{equation}
and unequal-site contractions of the same Majorana type vanish. For example,
\begin{align}
 IZ&=-\ii\gamma_{1,0}\gamma_{1,1},&
 ZI&=-\ii\gamma_{0,0}\gamma_{0,1},&
 ZZ&=-\gamma_{0,0}\gamma_{0,1}\gamma_{1,0}\gamma_{1,1},\\
 XX&=-\ii\gamma_{0,1}\gamma_{1,0},&
 XY&=-\ii\gamma_{0,1}\gamma_{1,1},&
 YX&=\ii\gamma_{0,0}\gamma_{1,0},\\
 YY&=\ii\gamma_{0,0}\gamma_{1,1}.&&&
\end{align}
The two charge words become $-\ii\gamma_{x,1}\gamma_{x+\ell,0}$ and $\ii\gamma_{x,0}\gamma_{x+\ell,1}$. After local cancellations, a same-parity quadratic entry contains at most six Majoranas, independently of $\ell$.

There are $\ell+2$ overlapping charge densities, with left endpoints $x=-\ell,\ldots,1$. Four are boundary placements, $-\ell,1-\ell,0,1$; the others have $j=-x\in\{1,\ldots,\ell-2\}$. For $\ell=3$ the boundaries are $-3,-2,0,1$ and the single internal placement is $x=-1$, so the same decomposition still applies. Define
\begin{equation}
 W_j=\begin{cases}
 g_jg_{\ell-1-j},&j\ \text{odd},\\
 g_{j+1}g_{\ell-j},&j\ \text{even}.
 \end{cases}
\end{equation}
Wick expansion of~\eqref{eq:Paulisign} gives the internal odd-block entries
\begin{equation}
 4g_\ell\quad\text{on the diagonal},\qquad
 8\gamma g_\ell-4W_j\quad\text{in the $U$ positions},\qquad
 16\gamma^2g_\ell-16\gamma W_j\quad\text{in the $E$ positions}.
\end{equation}
The four boundary placements together contribute $8g_\ell$ on the diagonal, $8\gamma g_\ell$ in the $U$ positions, and zero in the $E$ positions. Since
\begin{equation}
 \sum_{j=1}^{\ell-2}W_j=s_{\ell-1}+s_{\ell+1}-2\gamma g_\ell,
\end{equation}
the sum is exactly $4\ell g_\ell$, $C_\ell$, and $4\gamma C_\ell-16\gamma^2\ell g_\ell$. The even blocks have only boundary contributions. For instance, $IZ/IZ$ has two terms $4g_\ell$, $IZ/XY$ has two terms $4\gamma g_\ell$, and $XX/ZZ$ has four terms $-4\gamma g_\ell$. The other entries follow from the same multiplication or the stated symmetries, giving~\eqref{eq:evenblocks}.

These are polynomial identities for a real half-filled translation-invariant Gaussian functional. The supplied generic Clifford audit checks the placement identities with symbolic moments and the distinct endpoint/interior geometries. Finite-length symbolic comparisons and an independent normal-order implementation provide additional indexing controls; they are not the reason the formula holds for arbitrary odd charge length.

\subsection{An exact benchmark at inverse temperature one half}\label{app:benchmark}
For the integer coefficient vector in~\eqref{eq:benchmark}, let
\begin{equation}
 W=5|c_3|+7|c_5|+9|c_7|=3121473861.
\end{equation}
The degree-81 Taylor polynomial for $\tanh u$, generated either by its differential equation or independently by Bernoulli numbers, gives rational continuum moments $g_j^{\rm poly}$. The finite-resolvent remainder bounds each required moment error by
\begin{equation}
 \epsilon=\frac{|t_{41}|}{2}(1/2)^{83}<3.471\times10^{-42},
\end{equation}
where $\tanh u=\sum_{n\ge0}t_nu^{2n+1}$. The full rational $15\times15$ matrix at these moments obeys $M^{\rm poly}>3I$; an independent rational $LDL^\dagger$ calculation has fifteen positive pivots after subtracting $3I$.

For the smaller cutoff $56$, the finite-grid step uses an analytic Fourier-alias bound, not polynomial exactness on a grid too small for that polynomial. At $\beta=1/2$, the occupation function is analytic with modulus at most one in $|\Im k|\le1$: the imaginary part of $\cos(k+\ii y)$ has magnitude at most $\sinh1<3/2<\pi/2$, so the exponential in its denominator has positive real part. Since $e>65/24>8/3$, both shifted grids have moment error at most
\begin{equation}
 e_N=\frac{2(3/8)^{N-8}}{1-(3/8)^N}.
\end{equation}
A parity-conditioning estimate on nine sites is
\begin{equation}
 \eta_9=512\frac{(1/2)^{N-9}+(1/2)^N}{1-(1/2)^N}.
\end{equation}
Put $K_9=17!!=34459425$. The physical matrix differs from the polynomial reference by at most
\begin{equation}
 60W\,9K_9(e_N+\epsilon)+8W\eta_9.
\end{equation}
At $N=56$ the remaining lower margin exceeds $2.4934553330$, and the error decreases at larger even $N$. Thus the margin $2$ in the main text is valid. Failure of this conservative estimate at $N=54$ would not be evidence of an actual stationary bath there.

For the channel~\eqref{eq:cooling}, Kraus completeness follows from $E_0^\dagger E_0=I-(8/9)|+\rangle\langle+|$ and $E_1^\dagger E_1=(8/9)|+\rangle\langle+|$. Exactly three Hamiltonian bonds change. In the reference state with $a=g_1$, their energy change is
\begin{equation}
 \mathcal E(a)=-\frac23(2a+4a^2)-\frac{16}{9}(a+1/2)^2.
\end{equation}
In deriving it, $\langle XX\rangle=\langle YY\rangle=2a$, $\langle ZZ\rangle=-4a^2$, and the next-neighbor \emph{spin} correlators satisfy $\langle XIX\rangle=\langle YIY\rangle=4a^2$. They do not vanish merely because $g_2=0$. On $|a|\le1/2$, $|\mathcal E'(a)|\le68/9<8$, and each changed bond operator has norm at most two. The physical transfer therefore gives, for every even $N\ge56$,
\begin{equation}
 \Delta E\le\mathcal E(g_1^{\rm poly})+8(e_N+\epsilon)+6\eta_9
 <-0.1396599017165<-1/8.
\end{equation}
This is a deterministic local channel, without postselection. It demonstrates local energy decrease at a target for which the different conserved charge excludes stationary local noise.

\section{A continuous-temperature determinant certificate}\label{app:certificate}
We give the analytic reduction and finite certificate specification proving $D(\beta)>0$ in~\eqref{eq:detD}. All numbers used to decide signs are rational interval endpoints; displayed decimals below are summaries of those rational comparisons.

\begin{table}[ht]
\centering\small
\begin{tabular}{lll}\toprule
Temperature range & Main proof input & Certified lower bound\\\midrule
$0<\beta\le1/4$ & Rational Taylor polynomial and remainder & $D(\beta)/\beta^{16}>2^{-34}$\\
$1/4\le\beta\le128$ & Moment intervals, Bernstein rows, analytic remainder & $D(\beta)>2^{-66}$\\
$\beta\ge128$ & Uniform boxes about the cold moments & $D(\beta)>2^{-18}$\\\bottomrule
\end{tabular}
\caption{The three parts of the determinant proof. These establish witness coefficients and their bounds. The physical finite-size transfer uses a separate temperature subdivision in Appendix~\ref{app:transfer}.}\label{tab:detcert}
\end{table}

\subsection{Coefficients and endpoint bounds}
For $(a,b,c,d)=(-g_1,g_3,-g_5,g_7)$, the response matrix is
\begin{equation}
 R=\begin{pmatrix}
 b&-c&d\\
 3b&-5c&7d\\
 -4a^2-16ab&8ab+32ac-4b^2&-48ad-8ac-4b^2+8bc
 \end{pmatrix}.
\end{equation}
Direct polynomial multiplication verifies $\det R=8D$ and
\begin{align}
 u_3&=-6abd+4ac^2+2b^2c+3b^2d-4bc^2,\\
 u_5&=-3a^2d+2abc+b^3-2b^2c,\\
 u_7&=-2a^2c+2ab^2-b^3,\\
 R(u_3,u_5,u_7)^{\mathsf T}&=D(1,1,0)^{\mathsf T}.
 \label{eq:Cramer}
\end{align}
Thus $c_\ell=u_\ell/D$ whenever $D\ne0$.

For $0<\beta\le1/4$, write $\tanh z=\sum_{n\ge0}t_nz^{2n+1}$ with
\begin{equation}
 t_0=1,\qquad
 t_n=-\frac1{2n+1}\sum_{j=0}^{n-1}t_jt_{n-1-j}.
\end{equation}
The degree-41 polynomial has remainder at most $|t_{21}|\beta^{43}$ for $|z|\le\beta$. This follows from the finite geometric remainder in the positive-denominator partial-fraction representation below. Each Fourier moment therefore has error at most $|t_{21}|\beta^{43}/2$. In the substituted determinant polynomial, every power below $\beta^{16}$ cancels, and the coefficient of $\beta^{16}$ is $1/11147673600$. Write the resulting quotient as $d_0+\sum_{j\ge1}d_j\beta^{2j}$. On the segment between exact and polynomial moments each coordinate has modulus at most $\beta$, so the $\ell^1$ gradient norm of the quartic $D$ is at most $48\beta^3$. Therefore
\begin{equation}
 \frac{D(\beta)}{\beta^{16}}
 \ge d_0-\sum_{j\ge1}|d_j|16^{-j}-24|t_{21}|4^{-30}
 >7.72780170384\times10^{-11}>2^{-34}.
 \label{eq:hotD}
\end{equation}
The finite rational polynomial and the exact difference from $2^{-34}$ are saved in the certificate.

For the cold endpoint set $h_n=(-1)^{n+1}g_{2n+1}$. Shifting the Fourier integral gives
\begin{equation}
 h_n=\frac1\pi\int_0^{\pi/2}\sin((2n+1)u)\tanh(\beta\sin u)\,du,
 \qquad
 \left|h_n-\frac1{\pi(2n+1)}\right|
 \le\frac{(2n+1)\pi}{8\beta^2}.
 \label{eq:coldmoments}
\end{equation}
Use $|\sin(\ell u)|\le\ell u$, $\sin u\ge2u/\pi$, and $1-\tanh x\le2e^{-2x}$ for the second inequality. Exact gradient bounds on the four boxes at $\beta=128$, using $3.14159<\pi<3.14160$, imply for every $\beta\ge128$
\begin{equation}
 D>5.90438954377\times10^{-6}>2^{-18}.
 \label{eq:coldD}
\end{equation}
This is a uniform box bound, not a fitted low-temperature asymptotic.

\subsection{Moment enclosures on the compact interval}
The cosh product, differentiated logarithmically, yields
\begin{equation}
 \tanh(\beta x)=\frac{2x}{\beta}\sum_{m\ge1}\frac1{x^2+\omega_m^2},
 \qquad \omega_m=\frac{(2m-1)\pi}{2\beta}.
 \label{eq:partialfractions}
\end{equation}
For $q_m=(\sqrt{1+\omega_m^2}+\omega_m)^{-1}$, Fourier integration gives the positive representation
\begin{equation}
 h_n=\frac2\beta\sum_{m\ge1}\frac{q_m^{2n+2}}{1+q_m^2}
     =\sum_{m\ge1}\frac{q_m^{2n+1}}{\beta\sqrt{1+\omega_m^2}}.
 \label{eq:Matsubara}
\end{equation}
For the tail after $M$ explicit terms, expand each resolvent by the \emph{finite} identity
\begin{equation}
 \frac1{\omega^2+x^2}
 =\sum_{p=1}^{P}(-1)^{p-1}x^{2p-2}\omega^{-2p}
   +\frac{(-1)^Px^{2P}\omega^{-2P}}{\omega^2+x^2}.
\end{equation}
The coefficient multiplying $\omega^{-2p}$ in the $h_n$ integral is
\begin{equation}
 \frac{(-1)^{p+n-1}}{\beta\,2^{2p-1}}
 \binom{2p-1}{p-n-1},\qquad p\ge n+1.
\end{equation}
Even-zeta values supply the tail sums exactly through
\begin{equation}
 \pi^{-2p}\sum_{m>M}(2m-1)^{-2p}
 =\frac{(-1)^{p+1}(2^{2p}-1)B_{2p}}{2(2p)!}
   -\pi^{-2p}\sum_{m=1}^M(2m-1)^{-2p}.
\end{equation}
Every subtraction is outward enclosed. Bounding the decreasing odd-lattice remainder by its first term and its step-two integral gives the absolute error
\begin{equation}
 \frac1\beta\left[\frac{2\beta}{\pi(2M+1)}\right]^{2P+2}
 \left[1+\frac{2M+1}{2(2P+1)}\right].
 \label{eq:tailremainder}
\end{equation}
No interchange of two infinite asymptotic expansions is used.

The retained original implementation uses dyadic intervals of scale $2^{-2048}$, $M=192$, and $P=64$. Integer floor/ceiling implements outward multiplication, division, and reciprocal; integer square roots enclose the radicals. It encloses $\pi$ by the alternating Machin formula $16\arctan(1/5)-4\arctan(1/239)$. A second implementation uses scale $2^{-1792}$, $M=256$, $P=80$, the identity $\pi=4[\arctan(1/2)+\arctan(1/3)]$, a separate Bernoulli recurrence, and Fourier coefficients from Laurent convolution. It imports no scientific module from the first implementation. It independently regenerates all 10,388 moment boxes at the 2,597 nodes; containment in the first boxes is an additional comparison, not a premise of its own positivity test.

\subsection{Why the certificate covers every intermediate temperature}
Partition $[1/4,128]$ by $a_0=1/4$, $b_i=\min(9a_i/8,128)$, $a_{i+1}=b_i$. There are 53 intervals. On each interval $[a,b]$, use 49 equally spaced nodes and degree-48 interpolation of $D$ from its enclosing intervals.

For real $y>0$, the complex disk $|z-y|\le y/2$ lies in $\Re z>0$ and $|\Im z|\le\Re z$. For real $x$, the function $\tanh(zx)$ has no poles there and has modulus less than three. For $|\Re(zx)|\ge1/2$, use $|\tanh(zx)|\le\coth(1/2)<3$; otherwise $|\Im(zx)|\le1/2$ and
\begin{equation}
 |\tanh(u+\ii v)|^2=\frac{\sinh^2u+\sin^2v}{\sinh^2u+\cos^2v}<9.
\end{equation}
Integration on compact disks proves holomorphy of the moments and $|h_n|\le3/2$. The sum of absolute coefficients of $D$ is 12, so $|D|\le243/4<61$. Cauchy's estimate gives
\begin{equation}
 \frac{|D^{(49)}(y)|}{49!}\le61(2/a)^{49}\qquad(a\le y\le b).
\end{equation}
The real Lagrange remainder is consequently at most
\begin{equation}
 61\left[\frac{2(b-a)}a\right]^{49}\le\frac{61}{4^{49}}.
 \label{eq:Lagrangeremainder}
\end{equation}
Convert the interpolation polynomial to the Bernstein basis, which is nonnegative and sums to one on the interval. For each signed conversion row, positive coefficients multiply lower sample endpoints and negative coefficients multiply upper endpoints. Subtract~\eqref{eq:Lagrangeremainder}. Every resulting lower bound is greater than $2^{-66}$, in both exact implementations; the smallest exceeds $1.83923390854\times10^{-20}$. This proves strict positivity at all temperatures between nodes, not just at the nodes.

Together with~\eqref{eq:hotD} and~\eqref{eq:coldD}, this proves $D(\beta)>0$ for all $\beta>0$. Equations~\eqref{eq:Cramer} define real analytic coefficients on that interval. The same rational bounds imply, for $W=5|c_3|+7|c_5|+9|c_7|$,
\begin{equation}
 W\le2^{42}\beta^{-9}\ (0<\beta\le1/4),\qquad
 W<2^{72}\ (1/4\le\beta\le128),\qquad
 W<2^{19}\ (\beta\ge128).
 \label{eq:Wbounds}
\end{equation}
For the first bound use the positive representation~\eqref{eq:Matsubara}, $h_n\le\beta^{2n+1}$, and the absolute coefficient sums $19,8,5$ of $u_3,u_5,u_7$. The compact bound uses $|h_n|\le1/2$ and $D>2^{-66}$. The cold numerator boxes give the sharper $W<38262.957566$. The retained raw intervals, exact row denominators, and independent implementations are necessary computational components of this proof and accompany the manuscript.

\section{Transfer to the physical finite spin ring}\label{app:transfer}
This appendix proves the uniform finite-size step in Theorem~\ref{thm:spin}. Throughout, $N$ is even and $\beta>0$. Write $\tau_p$ for the unconditioned Gaussian Gibbs state in the fermionic twist corresponding to physical spin parity $P=p$, and $\sigma_p$ for its conditioning on $P=p$. The spin Gibbs state is the positive mixture of $\sigma_+$ and $\sigma_-$ with their actual partition-function weights. No equal-weight or Gaussian-mixture identification is assumed. We use $W=5|c_3|+7|c_5|+9|c_7|$ and its bounds~\eqref{eq:Wbounds}. The temperature subdivisions below control the finite-volume error; they are different from the hot, compact, and cold subdivisions used to prove determinant positivity in Appendix~\ref{app:certificate}.

\subsection{The signs of the two physical twists}
The closing hopping sign in sector $p$ is $-p$: $p=+1$ uses the antiperiodic grid and $p=-1$ the periodic grid. If $N=0\bmod4$, the periodic grid has two zero modes, while the antiperiodic negative-energy sea has $N/2$ occupied modes, an even number. If $N=2\bmod4$, the antiperiodic grid has two zero modes and the periodic filled sea has an odd number of modes. In the zero-mode grid, $\langle P\rangle_{\tau_p}=0$. In the other grid, its sign matches $p$. Thus in both sectors
\begin{equation}
 1+p\langle P\rangle_{\tau_p}\ge1,\qquad
 \Pr_{\tau_p}(P=p)\ge\frac12.
 \label{eq:parityprob}
\end{equation}
The correct sector-dependent twist is essential to this bound.
For any local observable $A$, projector conditioning gives
\begin{equation}
 \langle A\rangle_{\sigma_p}-\langle A\rangle_{\tau_p}
 =\frac{p\bigl(\langle PA\rangle_{\tau_p}
       -\langle P\rangle_{\tau_p}\langle A\rangle_{\tau_p}\bigr)}
       {1+p\langle P\rangle_{\tau_p}}.
 \label{eq:conditioningidentity}
\end{equation}
The denominator is at least one by~\eqref{eq:parityprob}. The following estimates bound the parity-inserted expectations in the numerator.

For a Gaussian state, insertion of full parity complements a Majorana index set in its Pfaffian expectation. If all covariance singular values are bounded by $q=\tanh\beta$, a Pauli expansion on at most $s$ sites gives the conservative trace-distance bound
\begin{equation}
 \norm{(\sigma_p)_I-(\tau_p)_I}_1
 \le\eta_s:=2^s\frac{q^{N-s}+q^N}{1-q^N}.
 \label{eq:paritybasic}
\end{equation}
Odd expectations vanish. This bound uses the conditioning identity directly and does not call the conditioned state Gaussian.

\subsection{A soft-mode estimate in the middle range}
For $\beta\ge1$, momenta within distance $1/\beta$ of the two Fermi points have covariance singular value at most $\tanh1<4/5$. Counting grid points in the two intervals of total length $4/\beta$ yields at least $2N/(\pi\beta)-4\ge N/(2\beta)-4$ such momenta. For $\beta\le1$, every momentum is soft. Thus
\begin{equation}
 m\ge\frac{N}{2\max(\beta,1)}-4
\end{equation}
is a common lower count. There are two Majorana singular values per momentum. Deleting $2k$ Majoranas leaves at least $2(m-k)$ small singular-value factors in the complementary principal covariance matrix. Singular-value interlacing and the square-root determinant formula for its Pfaffian bound that expectation by $(4/5)^{m-k}$. This argument neither inverts the covariance nor divides by a zero-mode eigenvalue.

For an even Pauli on $s$ sites, $k\le s$. The denominator in~\eqref{eq:parityprob} is at least one, and both the complementary Pfaffian and the full parity expectation obey the same weaker bound. Hence the Pauli expectation error is at most $2(4/5)^{m-s}$. Pauli orthogonality gives
\begin{equation}
 \norm{(\sigma_p)_I-(\tau_p)_I}_1
 \le2^{s+1}(4/5)^{m-s}.
 \label{eq:softparity}
\end{equation}

\subsection{Fourier aliasing and response-matrix errors}
The occupation function is analytic and bounded by one in the strip of half-width
$\kappa=\operatorname{arsinh}(\pi/(4\beta))$. Indeed, in that strip the imaginary part of $2\beta\cos k$ has magnitude at most $\pi/2$, so its exponential has nonnegative real part. Fourier coefficients therefore decay at least as $e^{-\kappa|j|}$. For the moments with $|j|\le8$, either shifted momentum grid differs from the continuum by at most
\begin{equation}
 e_N=\frac{2e^{-\kappa(N-8)}}{1-e^{-\kappa N}}.
 \label{eq:alias}
\end{equation}
Let $s=9$ and $K_9=(2s-1)!!=34459425$. A charge density contains two Pauli words with total absolute coefficient one. An entry of its adjoint dissipative response has Pauli coefficient sum at most two. There are $\ell+2$ overlapping densities and fifteen matrix rows. A degree-$2k$ Wick product changes by at most $k$ times the largest contraction error, with at most $(2k-1)!!$ pairings. Therefore the Gaussian alias contribution is bounded by
\begin{equation}
 60W\,9K_9e_N,
 \label{eq:aliasmatrix}
\end{equation}
since a Majorana contraction error is at most $2e_N$. Here the factor $60=15\cdot2\cdot2$ accounts for matrix rows, the Pauli coefficient sum, and conversion to a Majorana contraction, respectively. A local parity trace-norm error $\eta_9$ instead contributes at most $8W\eta_9$: on the two-spin algebra, $\norm{V}^2\le4\HS{V}^2$ and $\norm{\Diss{V}^*(q)}\le2\norm{V}^2\norm{q}$. This estimates the quadratic form directly. Each individual density/jump union occupies at most nine spins. The union of \emph{all} overlapping terms may occupy sixteen, so no assertion of nine-site support for the entire adjoint observable is used. For $N>16$ a common exterior Jordan--Wigner cut exists for this calculation.

\subsection{Cold transfer before averaging}
In each grid fill the negative-energy modes and leave zero modes empty to define a reference sea. For a Fourier Fock configuration, let $M$ count changed occupations relative to that sea. Each configuration is a pure Gaussian state; the parity-conditioned mixture need not be Gaussian.

Four half-rays leave the two Fermi points. A shell of Fermi distance $[j\pi/N,(j+1)\pi/N)$ contains at most four momenta. Using $|\cos k|\ge2\delta/\pi$ and an excitation probability at most $e^{-2\beta|\cos k|}$ gives, including zero modes conservatively,
\begin{equation}
 \mathbb E_{\tau_p}M\le\frac4{1-e^{-4\beta/N}}\le4+\frac N\beta,
 \qquad
 \mathbb E_{\sigma_p}M\le8+\frac{2N}\beta.
 \label{eq:excitationcount}
\end{equation}
The second inequality uses~\eqref{eq:parityprob}. For $|j|\le8$, the periodic function $e^{\ii jk}\mathbf1_{\cos k<0}$ has variation at most $2+2\pi|j|<53$. Its shifted-grid Riemann-sum error, allowing both zero-mode conventions, is below $64/N$. Changing $M$ occupations changes a number covariance by at most $M/N$ and a Majorana contraction by at most $2M/N$. The continuum thermal-to-sea Majorana error is below $1/\beta$ for $\beta\ge128$, by~\eqref{eq:coldmoments} for odd distances; nonzero even distances vanish and the on-site occupation is $1/2$. Thus the averaged contraction error is at most
\begin{equation}
 \frac{2\mathbb E_{\sigma_p}M}{N}+\frac{128}{N}+\frac1\beta
 \le\frac5\beta+\frac{144}{N}.
\end{equation}
Apply Wick's rule and telescope each product separately in each Fock configuration, whose contraction moduli are at most one, and only then average. This gives the cold response-matrix error
\begin{equation}
 30W\,9K_9\left(\frac5\beta+\frac{144}{N}\right).
 \label{eq:coldmatrix}
\end{equation}
The order of these operations is indispensable: Wick factorization is not applied to $\sigma_p$ itself.

\subsection{One cutoff for all positive temperatures}
Combine~\eqref{eq:Wbounds} with the preceding bounds. The following comparisons are exact rational certificate comparisons.

For $0<\beta\le2^{-40}$ and even $N\ge20$, the inequalities $e^{-\kappa}<\beta$ and $\tanh\beta\le\beta$ give total response error at most
\begin{equation}
 2160\,2^{42}K_9\beta^{N-17}+2^{56}\beta^{N-18}.
\end{equation}
At $\beta=2^{-40}$, $N=20$, this is less than $5.961\times10^{-8}$; both terms decrease at smaller $\beta$ or larger $N$.

For $2^{-40}\le\beta\le2^{64}$, we have $W\le2^{402}$ and $\kappa\ge2^{-66}$. At $N\ge2^{80}$, $\kappa(N-8)>8192$, so $e_N\le4\cdot2^{-8192}$. Also $m\ge32764$ and
\begin{equation}
 \eta_9\le2^{10}(4/5)^{32755}\le2^{-8178}.
\end{equation}
It follows that
\begin{equation}
 60\,2^{402}\,9K_9(4\cdot2^{-8192})+8\,2^{402}\,2^{-8178}
 <2^{-7753}<2/9.
\end{equation}
Finally, for $\beta\ge2^{64}$, $N\ge2^{80}$, equation~\eqref{eq:coldmatrix} and $W<2^{19}$ give
\begin{equation}
 30\,2^{19}\,9K_9(5\cdot2^{-64}+144\cdot2^{-80})
 <0.001322765321<2/9.
\end{equation}
These three regions cover every finite positive $\beta$. Subtracting their errors from the strict infinite-reference margin $20/9$ leaves a physical margin at least two, separately in both sectors and therefore in their actual positive mixture.

Every centered one-spin jump embeds in a two-spin algebra with unchanged normalized Hilbert--Schmidt norm. Summing the positive quadratic forms gives~\eqref{eq:spinmargin}. Since $[Q_N,\rho_{N,\beta}]=0$, arbitrary coherent compensation has zero expectation at this target. Exact stationarity forces every centered jump to vanish. The sublattice unitary described in the main text transfers the conclusion to negative $\beta$, completing the proof.

\section{Sharp hot coefficient cost within the three-charge span}\label{app:cost}
We prove Theorem~\ref{thm:cost} uniformly over all temperature-dependent coefficient choices. Write $\gamma=g_1$, and use the response coordinates $(S,T,U)$ of~\eqref{eq:STU}. Positive definiteness of the complete matrix in Appendix~\ref{app:response} implies $S>0$, $T>0$, and
\begin{equation}
 \lambda_\beta(\mathbf c)\le4T.
 \label{eq:lambdaupper}
\end{equation}
The last inequality follows by taking the average of the four eigenvalues of an odd block. Compress that block to the normalized vectors $(e_1+e_4)/\sqrt2$ and $(e_2+e_3)/\sqrt2$. Its matrix is
\begin{equation}
 \begin{pmatrix}4T+E&2U\\2U&4T+E\end{pmatrix}>0.
\end{equation}
Since $E=4\gamma U-16\gamma^2T$ and $|\gamma|<1/2$, the two eigenvalue inequalities rearrange to
\begin{equation}
 -2(1-2\gamma)T<U<2(1+2\gamma)T,
 \qquad |U|<(2+4|\gamma|)T.
 \label{eq:Unecessary}
\end{equation}
These are necessary conditions for every coefficient vector with a positive full response, not an ansatz on the response coordinates.

Use $(a,b,c,d)=(-g_1,g_3,-g_5,g_7)$ only in the following inverse row. Exact inversion gives
\begin{align}
 c_7&=p(\beta)S+q(\beta)T+r(\beta)U,\\
 p&=-\frac{5a^2c-6ab^2-4abc+3b^3}{2D},\\
 q&=\frac{a^2c-2ab^2-4abc+b^3}{2D},\\
 r&=-\frac{bc}{4D}.
 \label{eq:inverserow}
\end{align}
The ordinary Taylor series of $\tanh$ is analytic for $|z|<\pi/2$. If $\tau_m$ is the coefficient of $z^m$ in that series, Fourier integration yields for odd $\ell$
\begin{equation}
 g_\ell=-\sum_{\substack{m\ge\ell\\m\text{ odd}}}
 \frac{\tau_m}{2^{m+1}}\binom{m}{(m-\ell)/2}\beta^m.
\end{equation}
Formal division after the exact leading cancellation in $D$ is therefore an analytic asymptotic calculation. The required terms are
\begin{align}
 D&=\frac{\beta^{16}}{11147673600}+O(\beta^{18}),\\
 p&=-60480\beta^{-7}-47232\beta^{-5}+O(\beta^{-3}),\\
 q&=-483840\beta^{-9}-550656\beta^{-7}+O(\beta^{-5}),\\
 r&=-120960\beta^{-8}-102384\beta^{-6}+O(\beta^{-4}).
 \label{eq:inverseasymptotics}
\end{align}
For sufficiently small positive $\beta$, $p<0$ and
\begin{equation}
 L(\beta):=-q-(2+4|\gamma|)|r|>0,
 \qquad \beta^9L(\beta)\longrightarrow483840.
\end{equation}
Even when $S/T$ is unbounded, its contribution $pS$ is nonpositive. Equations~\eqref{eq:Unecessary}--\eqref{eq:inverserow} imply $c_7\le-LT$, and therefore
\begin{equation}
 \frac{B(\mathbf c)}{\lambda_\beta(\mathbf c)}
 \ge\frac{|c_7|}{\lambda_\beta(\mathbf c)}\ge\frac{L(\beta)}4.
\end{equation}
This proves the uniform lower limit $120960$ without an assumption that any coefficients or response ratios remain bounded.

For the upper limit use the retained coefficients $\mathbf c_*=R^{-1}(1,1,0)^{\mathsf T}$. Their leading terms are~\eqref{eq:hotcoeff}, so $B(\mathbf c_*)\sim483840\beta^{-9}$. At $|\gamma|\le1/4$, the full spectrum~\eqref{eq:responsespectra} shows
\begin{equation}
 \lambda_\beta(\mathbf c_*)=4-16\gamma^2\longrightarrow4.
\end{equation}
The even blocks are bounded below by four in this range and hence do not determine the minimum. The bound $|\gamma|\le\beta/4$ ensures that this range includes a punctured neighborhood of zero. The two limits prove~\eqref{eq:cost}. This argument concerns the full complex thermodynamic response and precisely the basis $(T_3,T_5,T_7)$; it does not establish an optimum over all observables with eight-spin densities.

\section{Proof obligations and verification scope}\label{app:evidence}
The mathematical arguments, exact computations, and formal records serve different purposes. Table~\ref{tab:proofscope} identifies the obligations of the principal proofs. The analytic arguments in Appendices~\ref{app:response}--\ref{app:transfer} are present even where no corresponding Lean theorem is supplied.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.19}
\begin{tabularx}{\textwidth}{@{}p{0.18\textwidth}X p{0.29\textwidth}@{}}
\toprule
Obligation & Mathematical argument & Role of computation\\
\midrule
CAR necessity and realization & Fixed-target graded flux, support-local derivatives, Clifford kernel, Fej\'er--Riesz factors, and detailed balance (Section~\ref{sec:CAR}). & Exact local identities and finite complex controls check conventions. No finite matrix test proves the general-$r$ equivalence.\\
Hopping and five modes & Exponential zero count, coalescing interpolation, affine positivity, and explicit quadratic factors (Appendices~\ref{app:interpolation}--\ref{app:fiveconstruct}). & Rational exponential enclosures certify the root bracket; symbolic checks verify construction identities.\\
Five-mode residual & Cone margins, faithful two-mode restriction, Clifford gradient, and the spectral width of $Q$ (Appendix~\ref{app:Q5}). & Directed rational intervals certify the four margins and thermal lower bound.\\
Spin response & Finite local-density sum, Pauli multiplication, Wick contractions, and the full complex phase change (Appendix~\ref{app:response}). & Symbolic placement audit checks all 225 entries and boundary/interior geometries.\\
Witness for all $\beta>0$ & Endpoint bounds, Matsubara representation, tail enclosure, holomorphy, and Cauchy--Lagrange remainder (Appendix~\ref{app:certificate}). & Directed intervals at 2,597 nodes and exact Bernstein conversion certify 53 compact panels. Analytic remainder bounds connect the nodes.\\
Physical spin inequality & Correct twists and parity conditioning, soft modes, Fourier aliasing, and configuration-wise cold Wick estimates (Appendix~\ref{app:transfer}). & Exact scalar budgets validate the stated sufficient cutoff. Small-ring matrix checks are diagnostics of conventions.\\
Optimal coefficient cost & Necessary positivity inequalities and an inverse-row asymptotic uniform over coefficient choices (Appendix~\ref{app:cost}). & Rational series and characteristic-polynomial checks support the algebra; the optimization argument is written explicitly.\\
\bottomrule
\end{tabularx}
\caption{How to audit the proofs. Each exact computation is used together with the displayed mathematical identification of its inputs. Passing a checker alone is not an end-to-end physical proof.}\label{tab:proofscope}
\end{table}

\paragraph{Two formal records with separate status.}
The historical external packet reports a Lean~4.34.1 replay of 66 substantive modules, with 5,602 named declaration records and the standard reported axiom dependencies \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Its components include arbitrary-ancilla graded flux, coherent cancellation under commutation, declared response/determinant/Cramer algebra and conditional positivity, and specified finite polynomial, interval-row, mesh, and scalar-budget calculations. Its supplied receipts and source/log maps are historical evidence, not a fresh build performed for this review.

A separately accepted current-toolchain companion contains exactly two local modules. These use actual two-mode Jordan--Wigner matrices to establish the CAR/parity identities and the normalized Hilbert--Schmidt graded-gradient inequality for every complex $4\times4$ operator, including the Majorana coefficient identification. The companion has its own supplied cold-build and joined-review records. It supplies a local algebraic component of Appendix~\ref{app:Q5}; it does not identify the Gibbs restriction, prove the cone margins or thermal eigenvalue bound, perform the five-mode embedding, or derive the final physical constants. The two records do not constitute a combined 68-module build or acceptance.

\paragraph{Excluded formal bridges.}
The declared formal spin response assumes moment and determinant hypotheses. The supplied Lean evidence does not establish its full physical Pauli/Wick/Gibbs identification, all analytic moment and interpolation-remainder estimates, or the parity-conditioned finite-ring transfer. The complete feasibility equivalence, five-mode classification and residual, and hot-cost optimum are not end-to-end formal theorems in either packet. A separate historical trimer stationarity calculation is not a premise of the results here and does not formally establish its logarithmic locality, primitivity, or reversibility obstruction. These exclusions concern formal coverage; they do not remove the written analytic arguments supplied for the present claims.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000014&version=1}{Palomar registration} and \href{https://github.com/LeanPool/lean-pool/pull/1195}{merged Lean Pool PR~\#1195} cover Theorem~1 for faithful, translation-invariant, number-conserving Gaussian states on finite CAR rings. They verify the equivalence of stationary positive-noise feasibility, the circle and Gram criteria, and a same-support linear bath with strictly positive noise, zero Hamiltonian, and both detailed-balance symmetries. The tensor-spin witnesses have a separate scope.
\par

\section*{Acknowledgments and availability}

The author thanks the researchers cited where their methods and results are used, and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. The accompanying editable release contains the manuscript, figure sources, retained proof derivations and exact-certificate data, replay instructions, qualified formal records, and the source/version index. The unchanged full research lineage and comparison manuscripts remain in the supplied source package. A public archival record has not yet been assigned. Saved comparison full texts, exact versions, original URLs, and reading limits are indexed in the editable companion.

\clearpage
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}